\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hyphens]{url}
\usepackage[colorlinks=true,allcolors=black,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={A superlinear lower bound for unweighted directed distance preservers with floor(sqrt(n)) pairs},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfkeywords={distance preservers, unweighted digraphs, unique shortest paths, lower bounds}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\pairs}{\lfloor\sqrt n\rfloor}
\newcommand{\gain}{\sqrt{\frac{\log\log n}{\log\log\log n}}}

\title{A superlinear lower bound for unweighted\\
directed distance preservers with $\pairs$ pairs}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 31, 2026}

\begin{document}
\maketitle

\begin{abstract}
For every sufficiently large integer $n$, we construct a simple unweighted
digraph on $n$ vertices with exactly $\pairs$ distinct reachable ordered
pairs for which every exact distance preserver requires
$\Omega\bigl(n\sqrt{\log\log n/\log\log\log n}\bigr)$ arcs.
The unique shortest paths for these pairs cover every arc.
In undirected graphs, linear size suffices at this budget.
Wu and Peng separate grid routes by assigning integer lengths.
Subdividing every arc even once would leave at most twice as many
arcs as vertices. We replace grid vertices by blocks of intersecting
lattice lines. Many routes share a long chain between blocks.
For each generating pair, the chain lengths force every shortest
walk to visit the prescribed blocks in order. Within one block a
walk can switch lines at no extra cost by ending one offset lower.
Summing the increments of a linear functional over the route cancels
the offsets, forcing a shortest walk to follow its incoming line in
each block. Each passage on this route frees a
different digit of the line label, so the destination fixes every exit.
\end{abstract}

\section{Introduction}

How many distances can one always preserve with linearly many arcs?
Let $G$ be an $n$-vertex digraph with unit arc lengths. A simple
digraph has no loops and at most one arc per ordered pair.
Write $d_G(s,t)$ for the minimum length of a directed walk from
$s$ to $t$, or $+\infty$ if none exists. For a set $\mathcal P$ of $p$
ordered pairs, an \emph{exact distance preserver} is a spanning
subgraph $H\subseteq G$ with $d_H(s,t)=d_G(s,t)$ for each $(s,t)\in\mathcal P$.

In undirected graphs, even with weights, Coppersmith and
Elkin~\cite{ce} proved that $O(n+p\sqrt n)$ edges suffice.
At $p=\pairs$ this is linear. For unit-length digraphs the answer
is different.

\begin{theorem}\label{thm:main}
There is an absolute constant $c>0$ such that, for every sufficiently
large integer $n$, some simple unweighted digraph $G$ on exactly $n$
vertices has at least
\[
                         c\,n\gain
\]
arcs and a set of exactly $\pairs$ distinct reachable ordered pairs
with the following property. Each pair has a unique shortest path in
$G$, and every arc of $G$ lies on at least one of these paths.
Consequently the only exact distance preserver for these pairs is $G$.
\end{theorem}

Bodwin and Vassilevska Williams~\cite[Conjecture~3]{bvw} proposed
that $O(n+(np)^{2/3})$ edges suffice in unweighted \emph{undirected}
graphs. At $p=\pairs$ we have $(np)^{2/3}\le n$, so
Theorem~\ref{thm:main} rules out the directed analogue of this bound.
For unweighted undirected graphs, Green-Maimon and Parter~\cite[Theorem~1.2]{gp}
proved an $O(n+(np\log n)^{2/3})$ bound for every inclusion-minimal
preserver, one in which deleting any edge changes a demanded distance.

\paragraph{The directed threshold.}
Bodwin~\cite[Theorem~1 and Open Question~1 in the preprint]{bod}
asked how large $p$ can be if linear size is always to suffice,
allowing different answers for weighted and unweighted digraphs.
His bound of $O(n+n^{2/3}p)$ arcs for weighted digraphs gives linear
size for $p=O(n^{1/3})$. Theorem~\ref{thm:main} excludes the
square-root endpoint even with unit lengths. The largest such budget
for unweighted digraphs remains open.

For unweighted digraphs, Hoppenworth, Xu, and Xu~\cite[Theorem~5.1
in the preprint]{hxx} give the upper bound
$\widetilde O(n+n^{5/6}p^{2/3})$, or $\widetilde O(n^{7/6})$
at $p=\pairs$. At the same budget, Lin~\cite[Theorem~1]{lin}
gives $O\bigl(n^{7/6}(\log\log n/\log n)^{1/3}\bigr)$ arcs for
positive lengths. For nonnegative lengths and $1\le p\le n$,
Peng and Wu~\cite[Theorem~1]{pw} show that every inclusion-minimal
preserver has $O(n+(np)^{3/4})$ arcs. This gives $O(n^{9/8})$
at $p=\pairs$.

The finite-stretch lower bound of Hoppenworth, Xu, and Xu~\cite[Theorem~6.1
in the preprint]{hxx} is $\Omega((np)^{2/3})$. The expression
$(np)^{2/3}$ is only $\Theta(n)$ at the square-root scale.
Moreover, the construction uses weights and assumes $\sqrt n\le p\le n^2$,
a range that excludes $\pairs$ for nonsquare $n$.

For reachability alone, Abboud and Bodwin~\cite[Theorem~2 in the
preprint]{reach} proved that $O(n+(np)^{2/3})$ arcs suffice in
digraphs. For large $n$ such a preserver in the graph of
Theorem~\ref{thm:main} omits an arc of some demanded shortest path.
The pair remains reachable, so it admits a detour. Uniqueness makes
that detour strictly longer.

\paragraph{Sharing long paths.}
Wu and Peng~\cite[Theorem~1]{wp} constructed digraphs with positive
integer lengths forcing at least
$(1-o(1))n\sqrt{\log n/\log\log n}$ arcs at $p=\pairs$.
The obstacle to replacing these lengths by hop counts is the cost
in vertices. Private subdivisions inserting $X$ vertices into a
graph with $a$ vertices and $m$ arcs give an arc-to-vertex ratio of
$(m+X)/(a+X)$. Subdividing every arc at least once gives $X\ge m$,
so this ratio is at most two.

The obstacle product of Abboud and Bodwin~\cite[p.~28:4]{ab} extends outer
edges into long paths and replaces outer vertices by inner graphs.
Bodwin et al.~\cite[Section~2.1]{bh} distinguish detours through a
different sequence of inner graphs from those within the prescribed
sequence. Subdivision penalizes the former. Here the outer arcs
have different transit times. Sharing a directed chain among many
routes saves vertices but gives each walk a choice of exits.

Each route in the weighted construction gives an ordered list of
vertices. We replace each vertex by a block of intersecting lattice
lines. On passing to the next block, a walk can leave the shared
chain on a line with a different label. If two passages could change
the same digit of this label, a walk could change it at the first and
restore it at the second. A walk that changes lists can indeed revisit
a digit position.

For a generating pair we first use the transit times to force every
shortest walk to visit the prescribed blocks in order. Within one
block a walk can switch lines without taking an extra step, since
a drop in the line's offset can compensate for lost progress.
Over the full route the offsets cancel. Summing the increments of a
linear functional then forces a shortest walk to follow its incoming
line in each block. Only now can we use the routing rule of a butterfly
network~\cite[Section~2 of the preprint]{pat}. On the prescribed list
each passage frees a different digit, so the final label fixes every
exit. The number of lines per color grows in proportion to their
length. This lets us fit the required digits without exceeding the
pair budget.

\section{An ordered table of block visits}\label{sec:table}

Changing the block order should add more hops between blocks than
a walk could save inside them. We encode the order by lists and assign
integer costs to the moves between consecutive entries.
Write $[m]=\{0,\ldots,m-1\}$. Fix an integer $k\ge2$ and put
\begin{equation}\label{eq:grid}
       q=k^2 k!,\qquad N=q^{2k},\qquad B=16k^2q^2,\qquad W=kB^k.
\end{equation}
There are $N$ indices, one for each block. For each \emph{color}
$i\in[k]$ we partition the indices into ordered lists.
A \emph{transition} is an ordered pair of consecutive indices on a
list. A \emph{table walk} follows transitions, with permission to change
lists at any index and to repeat indices. Given integers $\sigma(e)$
on transitions, let $S(Q)$ be their sum along a table walk $Q$, with
multiplicities.

\begin{lemma}[Ordered grid table]\label{lem:table}
There are such partitions with the following properties.
\begin{enumerate}
\item Each list has at least two indices and no repetitions. The
ordered endpoint pairs of the lists are distinct, and the total number
$p_0$ of lists satisfies
\begin{equation}\label{eq:p0}
                    p_0\le k!q^{k-1}=\frac{\sqrt N}{k^2}.
\end{equation}
\item Each transition occurs just once in the table. There are
$kN-p_0$ transitions.
\item The transitions admit integers $1\le \sigma(e)<W$ such that,
for every list $P$ and every table walk $Q$ with the same ordered
endpoints,
\begin{equation}\label{eq:gap}
                    Q\ne P \quad\Longrightarrow\quad S(Q)\ge S(P)+1.
\end{equation}
\end{enumerate}
\end{lemma}

This is the finite construction of Wu and Peng~\cite[Theorem~2 and
its proof]{wp}, with $q$ chosen to leave the factor $k^2$ in
\eqref{eq:p0}. We defer the grid proof to Section~\ref{sec:grid}.
Until then we use only the properties in Lemma~\ref{lem:table}.

\paragraph{How much sharing is needed?}
Suppose each block carries $D$ lines of $L$ vertices for every color,
and we ask for one path per list and line label. The number of demands
is $p_0D$. If the lines of one color are disjoint, the blocks contain
at least $NDL$ vertices. The relevant comparison is
\[
                  \frac{(p_0D)^2}{NDL}\le\frac{D}{k^4L}.
\]
With $D=k^3L$ the right side is $1/k$. To gain a factor of order $k$
in density, we must fit the $kD$ lines into $O(DL)$ vertices while
keeping their arcs distinct.

A prescribed route costs at most $N(L-1)$ hops inside the blocks.
Thus $NL$ hops per unit of transit cost make the gap in
\eqref{eq:gap} decisive. Suppose we can group the $D$ labels into
classes of size $r$ at each transition. With fewer than $kN$ transitions
and at most $NLW$ new vertices per chain, we use at most
$kN(D/r)NLW$ new vertices. Setting $r=kNW$ makes this bound $NDL$.
The next two sections realize these counts while keeping the
prescribed routes unique.

\section{Directed lines in a lattice}\label{sec:block}

Lines of different colors may meet, but a point on a line should
determine the line once its color is known. We choose the starting
points to make the labels recoverable and the step vectors to
measure the loss from changing direction.

Let $L\ge2$ be an integer and set $D=k^3L$. Each color $i\in[k]$
has $D$ lines in a block, with labels $(c,b)\in[k^2]\times[kL]$.
We call $c$ the \emph{offset}. In order of increasing $t$, the
line of color $i$ with label $(c,b)$ visits
\begin{equation}\label{eq:line}
 z_i(c,b,t)=(c-2ib,b)+t u_i,\qquad
 u_i=(k^2-i^2,i),\qquad t\in[L].
\end{equation}
Only the listed points of $\mathbb Z^2$ are vertices. Equal points
in one block are identified, and different blocks are disjoint.
Consecutive points on a line form a directed unit arc, regardless
of the Euclidean length of $u_i$. A crossing or an intermediate
lattice point does not split an arc.

To measure progress in direction $i$, let $f_i(x,y)=x+2iy$ and
$M_i=k^2+i^2$. Substitution in \eqref{eq:line} gives
\begin{equation}\label{eq:height}
      f_i(z_i(c,b,t))=c+M_it,\qquad
      f_i(u_j)=M_i-(i-j)^2.
\end{equation}
The first identity recovers the offset and position of a point
on a color-$i$ line. The second says exactly how much progress in
direction $i$ a step of another color loses.

\begin{lemma}\label{lem:block}
Within one color the lines are vertex-disjoint. One block has between
$DL$ and $6DL$ vertices and exactly $kD(L-1)$ distinct arcs.
\end{lemma}

\begin{proof}
Given a point $(x,y)$ of color $i$, divide $f_i(x,y)$ by $M_i$.
Since $0\le c<k^2\le M_i$, the quotient is $t$ and the remainder
is $c$. Then $b=y-it$. This recovers the label and time, giving
$DL$ distinct vertices in one color. Each of its $D$ lines contributes
$L-1$ distinct arcs. The second coordinate of the displacement
determines the color, so the $kD(L-1)$ arcs are distinct. Every
step increases $x$, ruling out loops.

By \eqref{eq:line} all the points satisfy
\[
                -2k^2L\le x<k^2L,\qquad 0\le y<2kL.
\]
The rectangle contains $3k^2L\cdot 2kL=6DL$ lattice points.
\end{proof}

\paragraph{A switch that costs no extra hop.}
Call the points at $t=0$ and $t=L-1$ the start and end of the line.
The color-$0$ start $z_0(1,0,0)=(1,0)$ is also $z_1(1,0,0)$.
A single step of color $1$ reaches
\[
                  (1,0)+u_1=(k^2,1)=z_0(0,1,1).
\]
Another $L-2$ steps of color $0$ reach the end of a \emph{different}
color-$0$ line, still in $L-1$ hops. The drop in offset from $1$ to
$0$ pays exactly for the lost unit of $f_0$. On the prescribed sequence of blocks,
the initial and final offsets must agree. We will use this constraint
to rule out a tie.

\section{Shared directed passages}\label{sec:chain}

We now fix the sharing factor and the admissible line lengths by
\begin{equation}\label{eq:radix}
       r=kNW,\qquad L_0=r^N,\qquad L\in L_0\mathbb Z_{>0},
       \qquad D=k^3L.
\end{equation}
Each index receives a copy of the block in Section~\ref{sec:block}.
Since $r\ge2$, every admissible $L$ is at least two.
On a list $P=(a_0,\ldots,a_s)$ of color $i$, the transition
$e=(a_h,a_{h+1})$ has position $h$, starting at zero.
Lemma~\ref{lem:table} makes $P,i,h$ unique for the ordered pair $e$.

\paragraph{One free digit per transition.}
To share a chain among $r$ labels, we group them by the part of the
label that the passage must preserve. For $b\in[kL]$ we use $N$
base-$r$ digits, including leading zeros, and a high part
\[
            b=b_{\mathrm{high}}r^N+\sum_{d=0}^{N-1} b_d r^d,
             \qquad b_d\in[r].
\]
Here $b_{\mathrm{high}}\in[kL/r^N]$. At $e$ we fix the offset $c$,
the high part and every digit except $b_h$. Since $r^N$ divides
$kL$, each high part admits every string of $N$ digits. Varying
$b_h$ thus gives exactly $r$ labels per class and $D/r$ classes.
The position counter restarts on each list. Within one list the
positions are distinct and satisfy $0\le h<s<N$.

Figure~\ref{fig:digits} illustrates the rule with two binary digits.
If both stages freed the units digit, the histories
$00\to 00\to 00$ and $00\to 01\to 00$ would have equal cost.
Freeing the next digit at the second stage prevents this return.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.1cm,y=0.80cm,
    arr/.style={-{Stealth[length=4.3pt,width=4pt]},semithick},
    lab/.style={inner sep=2pt,font=\small\ttfamily},
    dot/.style={circle,inner sep=0pt,minimum size=3.4pt,fill}]
  \foreach \b/\y in {00/1.5,01/0.5,10/-0.5,11/-1.5}{
    \node[lab] (a\b) at (0,\y) {\b};
    \node[lab] (b\b) at (5,\y) {\b};
  }
  \foreach \b/\y in {00/1.5,10/0.5,01/-0.5,11/-1.5}{
    \node[lab] (c\b) at (10,\y) {\b};
  }
  \foreach \i/\y in {0/1,1/-1}{
    \node[dot] (x\i) at (1.35,\y) {};
    \node[dot] (y\i) at (3.65,\y) {};
    \node[dot] (u\i) at (6.55,\y) {};
    \node[dot] (v\i) at (8.65,\y) {};
    \draw[arr] (x\i)--node[above,font=\small\ttfamily]{\i*} (y\i);
    \draw[arr] (u\i)--node[above,font=\small\ttfamily]{*\i} (v\i);
  }
  \foreach \b/\i/\j in {00/0/0,01/0/1,10/1/0,11/1/1}{
    \draw[arr] (a\b.east)--(x\i);
    \draw[arr] (y\i)--(b\b.west);
    \draw[arr] (b\b.east)--(u\j);
    \draw[arr] (v\j)--(c\b.west);
  }
  \node at (2.50,2.02) {\small $h=0$};
  \node at (7.60,2.02) {\small $h=1$};
\end{tikzpicture}
\caption{Two stages of the digit rule in radix two. Each word stands
for a line in one block, and each horizontal arrow between dots stands
for a shared chain. The star marks the free digit. From \texttt{00},
exiting the first chain at \texttt{01} leaves only \texttt{01} and
\texttt{11} as final labels. The crossing without a dot is not a junction.}
\label{fig:digits}
\end{figure}

The labels in a class share a chain of transit time
$T_e=NL\sigma(e)\ge2$. Its $T_e-1$ fresh vertices
$w_1,\ldots,w_{T_e-1}$ belong only to this class at $e$.
Each color-$i$ line end in the class in block $a_h$ has an arc
to $w_1$. The middle arcs are $w_j\to w_{j+1}$ for $1\le j<T_e-1$.
The last vertex $w_{T_e-1}$ has an arc to each color-$i$ line start
in the class in block $a_{h+1}$. These are the only arcs incident
to the fresh vertices. Any entrance can lead to any exit in
$1+(T_e-2)+1=T_e$ hops. We call such a traversal a \emph{passage}.

The graph is simple. Within a class the entrances are distinct and
the exits are distinct by Lemma~\ref{lem:block}. Chains have disjoint
sets of fresh vertices, so even lines of different colors sharing
an endpoint cannot create parallel arcs. The chain arcs cannot be
loops or coincide with any internal arc of a block.

A list $P=(a_0,\ldots,a_s)$ of color $i$ and a label $(c,b)$
specify a \emph{generating demand} from the start of that line in
block $a_0$ to its end in block $a_s$. Distinct lists have different
ordered endpoint blocks. On a single list the starts distinguish
the labels, giving $p_0D$ distinct demands in total.

The \emph{prescribed path} follows the full line $(i,c,b)$ in each
successive block, always taking the exit with its own label.
It is simple since $P$ has no repeated index, each line has distinct
points and the chain interiors are disjoint. Its length is
\begin{equation}\label{eq:cost}
                   NL S(P)+(s+1)(L-1).
\end{equation}

\begin{samepage}
\section{Unique shortest paths in the unit graph}\label{sec:unique}

The switch in Section~\ref{sec:block} costs no extra hop on one visit.
The endpoints of the full route rule out such a switch in a shortest walk.

\begin{theorem}\label{thm:unique}
For each generating demand the prescribed path is the unique shortest
walk. The union of these paths is the whole arc set.
\end{theorem}
\end{samepage}

\begin{proof}
Fix a demand given by a list $P=(a_0,\ldots,a_s)$ of color $i$ and
a label $(c,b)$. Let $R$ be any directed walk between its endpoints.
We determine in turn the blocks, the directions inside them, and
the exits from the chains.

\medskip\noindent\emph{The block sequence.}
Since both endpoints are in blocks, every time $R$ enters a chain
it must complete a passage. Only passages change blocks. Recording
the initial block and each arrival in order, with multiplicities,
gives a table walk $Q$ with the endpoints of $P$. We retain even
visits on which $R$ uses no internal arc.

If $Q\ne P$, the passages alone take at least $NL(S(P)+1)$ hops by
\eqref{eq:gap}. Since $s+1\le N$, their cost exceeds the entire
prescribed length \eqref{eq:cost} by at least
\[
                  NL-(s+1)(L-1)\ge N>0.
\]
Hence we may assume $Q=P$. Each ordered transition now fixes the
color $i$ of its entrances and exits, and the total passage cost is
$NL S(P)$. There may still be many choices of chains.

\medskip\noindent\emph{The directions inside the blocks.}
Each passage runs from a color-$i$ end to a color-$i$ start.
The demand fixes the first start and last end. Write $c_j^-$ and
$c_j^+$ for the offsets at the start and end of visit $j$.
A passage can change $b$ but preserves the offset, so
\begin{equation}\label{eq:offset}
          c_0^-=c_s^+=c,\qquad c_j^+=c_{j+1}^- \quad(0\le j<s).
\end{equation}
Let $R_j$ be the internal part of this visit and $m_j$ its hop count.
Write $\ell(a)$ for the color of an internal arc $a$, counting arcs
with multiplicity in sums.
Evaluating the change in $f_i$ along the arcs of $R_j$ and at its two
endpoints, respectively, gives by \eqref{eq:height}
\[
        M_i m_j-\sum_{a\in R_j}(i-\ell(a))^2
                   =M_i(L-1)+c_j^+-c_j^- .
\]
A drop in offset can pay for a change of direction on one visit,
as in Section~\ref{sec:block}. But \eqref{eq:offset} gives
$\sum_j(c_j^+-c_j^-)=0$. Summing over the visits yields
\begin{equation}\label{eq:squares}
       M_i\left(\sum_{j=0}^s m_j-(s+1)(L-1)\right)
               =\sum_{j=0}^s\sum_{a\in R_j}(i-\ell(a))^2 .
\end{equation}
The passage costs agree, so the expression in parentheses in
\eqref{eq:squares} is the excess length of $R$. It is nonnegative,
and vanishes exactly when every internal step has color $i$.
In this case Lemma~\ref{lem:block} forces each visit to follow its
incoming line. Only the last point of that line is a color-$i$ end,
so the visit preserves the entire label.

\medskip\noindent\emph{The exits.}
At equality only a passage can change $b$. Consider position $h$
on $P$. No earlier passage freed $b_h$, so on entry this digit
still has its original value. No later passage frees it, so its
exit value persists to the last block. By Lemma~\ref{lem:block}
the final vertex determines the demanded label. Hence these values
agree for each $h$. The high part and unused digits never change.
For the prescribed transition the current line end has just one
entrance, the chain has a unique interior route, and only one exit
has the required label. This proves uniqueness.

To see coverage, fix a block and a color. The list of this color
through the block has a demand for each line label, so its paths
cover every internal arc of that color. At each chain the $r$
demands for its class use their respective entrances and exits,
and each uses every middle arc.
\end{proof}

If a preserver omitted an arc, a demand whose path uses that arc
would need a second shortest walk in the original graph. Thus every
arc is forced.

\section{The pair budget and arbitrary orders}\label{sec:count}

How many forced arcs do we obtain for a given number of vertices?
Let $n_*,m_*,p_*$ be the numbers of vertices, arcs and generating
demands before padding. Write $v_B$ for the number of vertices in
a block. Counting the contribution of each chain gives
\begin{align*}
 n_* &= Nv_B+\frac{D}{r}\sum_e (T_e-1),\\
 m_* &= NkD(L-1)+\frac{D}{r}\sum_e(T_e-2+2r),\qquad p_*=p_0D,
\end{align*}
where the sums range over the table transitions. Since there are
fewer than $kN$ transitions, the fresh vertices number at most
\[
                kN\cdot\frac Dr\cdot NLW=NDL
\]
by $r=kNW$. With Lemma~\ref{lem:block} and \eqref{eq:p0}, this gives
\begin{align}
  NDL &\le n_*\le 7NDL,\qquad m_*\ge NkD(L-1),\label{eq:size}\\
  p_*^2 &\le \frac{N}{k^4}D^2=\frac{NDL}{k}\le\frac{n_*}{k}.
  \label{eq:budget}
\end{align}
The equality in \eqref{eq:budget} uses $D=k^3L$. For fixed $k$,
both $p_*^2$ and the lower bound $NDL$ on the number of block
vertices are proportional to $L^2$. Thus the digit requirement can
force $L$ to be large without changing the ratio $p_*^2/(NDL)$.

We can now vary $L$ through multiples of $L_0$ and fill the remaining
space with isolated vertices. For each $k\ge2$ put
$T(k)=7Nk^3L_0^2$, using \eqref{eq:grid} and \eqref{eq:radix}.
Since $T(k)\to\infty$, for $n\ge T(2)$ there is a largest $k\ge2$
with $T(k)\le n$. For this $k$ we round down by setting
\[
              a=\left\lfloor\sqrt{n/T(k)}\right\rfloor,
                  \qquad L=aL_0 .
\]
Then $L$ is admissible, and $a\ge1$ gives $(a+1)^2\le4a^2$. Hence
\begin{equation}\label{eq:round}
       7NDL=T(k)a^2\le n<T(k)(a+1)^2\le 28NDL.
\end{equation}
By \eqref{eq:size} we have $n_*\le n$. Since $L-1\ge L/2$, we get
\begin{equation}\label{eq:force}
                m_*\ge \tfrac12 kNDL\ge kn/56 .
\end{equation}

Adding $n-n_*$ isolated vertices leaves every demanded distance
unchanged. By \eqref{eq:budget},
$p_*\le\lfloor\sqrt{n/k}\rfloor\le\pairs$. Each arc gives a
distinct ordered pair at distance one. No such pair is a generating
demand, since \eqref{eq:cost} exceeds one and is shortest by
Theorem~\ref{thm:unique}. By \eqref{eq:force},
$m_*\ge n/28\ge\sqrt n$ for sufficiently large $n$.
We add exactly $\pairs-p_*$ of these one-hop demands.
Simplicity gives each a unique shortest path, and the generating
demands still force every arc.

\paragraph{Inverting the threshold.}
All logarithms are natural. Stirling's estimate yields
$\log q=k\log k+O(k)$, whence $\log N\sim 2k^2\log k$.
As $B^k=(16k^2)^k N$, we have
\[
           r=k^2N^2(16k^2)^k,\qquad \log r\sim 2\log N.
\]
It follows from $L_0=r^N$ that
\begin{align*}
   \log T(k)&=2N\log r+\log(7Nk^3),\\
   \log\log T(k)&=\log N+O(\log\log N)\sim 2k^2\log k .
\end{align*}
For any fixed $K\ge2$, once $n\ge T(K)$ our choice gives $k\ge K$.
Thus $k$ tends to infinity with $n$. Maximality gives
$T(k)\le n<T(k+1)$. Although the thresholds may be far apart,
$\log\log T(k+1)/\log\log T(k)\to1$ since
$(k+1)^2\log(k+1)/(k^2\log k)\to1$.
Squeezing $\log\log n$ between these two double logarithms and
then taking one further logarithm gives
\[
       \log\log n\sim 2k^2\log k,\qquad
       \log\log\log n\sim 2\log k,\qquad
       k\sim\gain .
\]
Together with \eqref{eq:force} and Theorem~\ref{thm:unique}, this
proves Theorem~\ref{thm:main} subject only to Lemma~\ref{lem:table}.

The generating demands alone force the graph. By \eqref{eq:budget},
$p_*/\sqrt n\le1/\sqrt k\to0$. For each fixed $\alpha>0$,
\eqref{eq:force} therefore gives, for sufficiently large $n$,
\[
             p_*\le\lfloor\alpha\sqrt n\rfloor\le m_* .
\]
The same one-hop padding reaches exactly $\lfloor\alpha\sqrt n\rfloor$
demands. This construction gives no superlinear lower bound at
$p=\lfloor n^{1/2-\delta}\rfloor$ for fixed $0<\delta<1/2$.

\section{The finite ordered grid table}\label{sec:grid}

It remains to prove Lemma~\ref{lem:table}, which makes a wrong
sequence of blocks expensive. We follow Wu and Peng~\cite[proof of
Theorem~2]{wp}. Specifying a line in each of $k$ grids
would use $q^k=\sqrt N$ lists in one color even with only $q$
choices per grid. Leaving one grid unrestricted saves a factor of
$q$. The difficulty is to order that grid compatibly with the
line orders imposed on it by the other colors.

\subsection{Partitions and orders}

An index is a tuple
\[
        v=((x_0,y_0),\ldots,(x_{k-1},y_{k-1}))\in([q]^2)^k .
\]
For grid $a$ and color $i\ne a$ set
\[
                   s_{ai}=((i-a)\bmod k)-1
\]
using residues in $[k]$. In each row and each column the off-diagonal
entries run once through $0,\ldots,k-2$. For color $i$ we group
the indices by their tuples of ordinary integer labels
\begin{equation}\label{eq:labels}
                       (y_a+s_{ai}x_a)_{a\ne i}.
\end{equation}
Any fixed order of the grids works if we use the same order for
the place values below. We read them from $0$ to $k-1$.
Within each nonempty class we use lexicographic order, with key
$x_a$ at grid $a\ne i$ and $(-x_a,y_a)$ at grid $i$.
Thus the free grid runs in decreasing $x$, breaking ties by
increasing $y$. Constrained lines run in increasing $x$.
There are no ties in the full key, since on a constrained line
the label and $x_a$ determine $y_a$.

For instance, with $k=3$ the array of slope parameters is
\[
          (s_{ai})=
          \begin{pmatrix}
            - & 0 & 1\\
            1 & - & 0\\
            0 & 1 & -
          \end{pmatrix}.
\]
A list of color $1$ fixes $y_0$ and $y_2+x_2$ and uses the key
$(x_0,-x_1,y_1,x_2)$. All $q^2$ choices in grid $1$ are available
for every feasible choice of the other two points.

In general each list has at least $q^2$ indices. A label with
parameter $s$ ranges from $0$ to $(s+1)(q-1)$ and has at most
$(s+1)q$ values. Multiplying within each column and summing over
colors gives
\[
                 p_0\le k\prod_{s=0}^{k-2}\bigl((s+1)q\bigr)
                       = k!q^{k-1}=\frac{\sqrt N}{k^2}.
\]

\subsection{A strict comparison on every forward segment}

To separate ordered endpoints we need a comparison even for
nonconsecutive indices. We seek integer functions $H_i$ such that
on any forward move in a color-$i$ list, the increment of $H_i$
strictly exceeds that of each $H_j$ with $j\ne i$. A quadratic dependence
on the slope selects the correct column on a constrained grid. On the
free grid a large coefficient rewards decreasing $x$.
Set $A=4k^2q$, so $B=4Aq$, and put
\begin{align}
 h_{ai}(x,y)&=
 \begin{cases}
       -Ax, & a=i,\\
       -(2s_{ai}+1)y-s_{ai}^2x, & a\ne i,
 \end{cases}\label{eq:form}\\
 H_i(v)&=\sum_{a=0}^{k-1} B^{k-1-a}h_{ai}(x_a,y_a).
 \label{eq:potential}
\end{align}
Suppose $u$ precedes $v$ on a list of color $i$, with no requirement
that they be consecutive. For any function $H$ write
$\Delta H=H(v)-H(u)$. We claim
\begin{equation}\label{eq:win}
                       \Delta H_i>\Delta H_j\qquad(j\ne i).
\end{equation}

Consider the first differing grid $a$ and put
$d=\Delta x_a$, $e=\Delta y_a$. At this grid each line form with
parameter $t$ has range contained in $[-(t+1)^2(q-1),0]$.

If the first differing grid is free ($a=i$), either $d<0$ or
$d=0$ and $e>0$. For $d<0$ the increment $-Ad$ is at least $A$,
whereas every line form gains at most $(k-1)^2(q-1)<A$.
For $d=0$ the free form has increment zero and every line form
has increment $-(2t+1)e<0$.

Otherwise $a\ne i$. With $s=s_{ai}$ we have $d>0$ and $e=-sd$
by \eqref{eq:labels}. Which line form has the largest increment?
For parameter $t$ the increment is
\[
        -(2t+1)e-t^2d
           =\bigl(s^2+s-(s-t)^2\bigr)d .
\]
This is uniquely maximized at $t=s$, which occurs only in column $i$
of this row. The maximum is nonnegative, even for $s=0$, while
the free form has increment $-Ad<0$.

In both cases the advantage at grid $a$ is an integer at least one.
Every form in \eqref{eq:form} takes values in $[-A(q-1),0]$.
Thus the difference of two increments at a later grid can cost at
most $2A(q-1)$. In units of the place value $B^{k-1-a}$, the total
possible loss is at most
\[
             2A(q-1)\sum_{j=1}^{\infty} B^{-j}
                         =\frac{2A(q-1)}{B-1}<1.
\]
Earlier grids contribute zero, proving \eqref{eq:win}.

If two colors put the same two indices in the same order,
\eqref{eq:win} would give opposite strict inequalities. Thus two
lists of different colors see their common indices in reverse
order. Lists of a single color are disjoint. It follows that the
ordered endpoint pairs are distinct and each transition occurs
just once. Subtracting one per list from the $kN$ index occurrences
gives $kN-p_0$ transitions.

\subsection{Integer transit times}

The largest increment in \eqref{eq:win} can be zero, as when only
the free $y$ increases. It still exceeds the mean. We subtract
the mean and clear the denominator by setting
\[
                   F_i=kH_i-\sum_{j\in[k]} H_j .
\]
For a transition $e=(u,v)$ of color $i$, take
\[
              \sigma(e)=\Delta F_i
                      =\sum_{j\ne i}(\Delta H_i-\Delta H_j).
\]
Each summand is a positive integer. By \eqref{eq:potential},
\[
       0\le -H_j\le A(q-1)\frac{B^k-1}{B-1}<\frac{B^k}{2}.
\]
All the values lie in the same interval of width less than $B^k/2$,
so $|\Delta H_j|<B^k/2$. Each advantage is less than $B^k$, giving
$1\le\sigma(e)<kB^k=W$.

Fix a list $P$ of color $i$. The reduced cost of a transition $e$
of color $j$ with respect to $F_i$ is
\[
             \sigma(e)-\Delta F_i=k(\Delta H_j-\Delta H_i).
\]
This is zero for $j=i$ and at least $k$ otherwise. Along any table
walk $Q$ with the endpoints of $P$, the increments of $F_i$
telescope to $S(P)$, even when $Q$ repeats indices. A walk using
another color therefore costs at least $S(P)+k$. A walk using
only color $i$ must follow $P$, since the transitions of that
color form disjoint directed chains. This proves \eqref{eq:gap}
and completes the proof of Lemma~\ref{lem:table}.\enspace\hfill$\square$

\section*{Finite checks}

The program \texttt{verify.py} checks transition inequalities on
finite grid products and line identities on individual blocks.
On small auxiliary tables it expands the unit graph and uses
breadth-first search to test distances, uniqueness and arc coverage.
Reusing a digit produces ties. Equalizing passage lengths in an
example with a bypass produces shortcuts. These examples exceed
the square-root pair budget.

The program also tests finite instances of the counting and rounding
inequalities. For each $k\ge2$ the construction is finite. The rounding
and inversion in Section~\ref{sec:count} give the bound for every
sufficiently large $n$.

\section*{Formalization}

The companion Lean~4 archive
\nolinkurl{unweighted-directed-distance-preservers-lean4-v102.tar.gz}
formalizes Theorem~\ref{thm:main}, Lemmas~\ref{lem:table}
and~\ref{lem:block}, and Theorem~\ref{thm:unique}. Its proof of
Theorem~\ref{thm:main} uses the bound $\gain\le20k$ for the chosen
$k$ and sufficiently large $n$, which suffices with $c=1/1120$.

The archive contains its own \texttt{README.md} and \texttt{LICENSE}
at the top level. The paper's \texttt{README.md} gives commands to
extract it into an empty directory, check \texttt{SHA256SUMS} with
\texttt{shasum} and run \texttt{check\_bundle.py} with Python.
These checks verify the files and the records of earlier proof
replays. The archive's \texttt{README.md} gives separate instructions
for running the proof checkers.

\begin{samepage}
\section*{Author contributions and use of AI}

Qian Peng and Peiwei Wu conceived the research program, formulated the theoretical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.
\par
\end{samepage}

\end{document}